\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amssymb,mathtools,microtype}
\usepackage[hidelinks,pdfauthor={Anonymous},pdftitle={Almost-periodicity of extremal convolutions and Roth's theorem}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\m}{\mathfrak m}
\newcommand{\eps}{\varepsilon}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\Z}{\mathbb Z}
\allowdisplaybreaks[1]
\begin{document}
\title[Extremal convolutions and Roth's theorem]{Almost-periodicity of extremal convolutions and Roth's theorem}
\author{Anonymous}
\date{December 2026}
\begin{abstract}
Let $r_3(N)$ be the largest size of a subset of $\{1,\ldots,N\}$
containing no nonconstant three-term arithmetic progression. We prove
\[
 r_3(N)\ll N\exp\!\left[-c\left(
             \frac{\log N}{(\log\log(3N))^2}\right)^{1/4}\right].
\]
The main ingredient is an almost-periodicity theorem for a convolution
chosen by maximizing its squared $L^2$ norm with a power penalty on the
density of the averaging set. A positive rectangle expansion controls
the level sets used in a repeated common-sample argument. Local Chang
then gives an energy-preserving Bohr smoothing. Successively halving the
permitted logarithmic height of the smoothed density yields a rank cost
proportional to the logarithm of the density gain. We combine this with
Fourier lifting and sifting to obtain the stated bound.
\end{abstract}
\maketitle

\section{Introduction}
Let $r_3(N)$ denote the maximum cardinality of a set
$A\subseteq[N]=\{1,\ldots,N\}$ containing no progression
$x,x+d,x+2d$ with $d\ne0$. Our main result is the following.

\begin{theorem}\label{main:roth}
There are absolute constants $c,C>0$ such that, for every $N\ge3$,
\begin{equation}\label{main:bound}
 r_3(N)\le CN\exp\!\left[-c\left(
       \frac{\log N}{(\log\log(3N))^2}\right)^{1/4}\right].
\end{equation}
In particular, $r_3(N)\le N\exp[-(\log N)^{1/4-o(1)}]$.
\end{theorem}

Roth proved that $r_3(N)=o(N)$ \cite{Roth}. Behrend's construction
\cite{Behrend} gives the lower bound
$r_3(N)\ge N\exp[-O(\sqrt{\log N})]$. Kelley and Meka \cite{KM}
obtained an upper bound of the form
$N\exp[-c(\log N)^{1/12}]$. Bloom and Sisask \cite{BS-improvement}
increased the exponent to $1/9$, and Raghavan \cite{Raghavan}
obtained an exponent $1/6-o(1)$. We use the density-increment
framework of these arguments. The improvement comes from choosing the
convolution to which almost-periodicity is applied by an extremal
principle.

Write $\mu_U=1_U/\m(U)$ for the normalized indicator of a nonempty
subset of a finite abelian group. In its global form, the extremal
principle chooses $U$ to maximize
\begin{equation}\label{intro:potential}
                  \m(U)^{1/K}\|h*\mu_U\|_2^2.
\end{equation}
Maximality controls the convolution averages over both smaller and
larger sets. Removing one point from a maximizing set gives a lower
bound for its inner product with the full average. These facts imply
that sufficiently large subsets have nearly the same convolution
average. The positive kernel $h\circ h$ can then be tested using its
level sets.

The common-sample argument follows the method of Croot and Sisask
\cite{CS}. Repeating the selection at decreasing scales limits the
number of possible sampled points. If the relevant logarithmic height
is $R$, the resulting set of almost-periods has logarithmic density
cost $O(KR\log(2R/\eps))$, under the hypothesis
$K\gg R\eps^{-4}$. Proposition~\ref{ap:main} proves a local form
with a boundary penalty, which is needed for Bohr sets.

The next step converts these almost-periods to a Bohr set by local
Chang. Temporary smoothings halve the permitted logarithmic height.
Only the last Bohr set is retained: convolution by all earlier
probability measures is removed using $L^\infty$ contraction.
At a density gain of size $\sigma$, the rank cost is
\begin{equation}\label{intro:increment-cost}
             \Delta d\ll L^2\log(2L)\log\sigma,
\end{equation}
where $L$ is comparable to the logarithm of the reciprocal initial
density. The radius loses a fixed power of $L$ per increment.
Summing $\log\sigma\le O(L)$ gives rank
$O(L^3\log(2L))$ and logarithmic reciprocal radius
$O(L\log(2L))$. Their product is
$O(L^4(\log(2L))^2)$, which accounts for
\eqref{main:bound}.

We prove the following counting statement. Progressions are ordered,
and constant progressions are included.

\begin{theorem}\label{main:count}
Let $P$ be an odd prime and let $A\subseteq\Z/P\Z$ have density
$\alpha>0$. Put $\lambda=\log(2/\alpha)$ and
\[
             T(A)=|\{(x,y,z)\in A^3:x+z=2y\}|.
\]
There is an absolute constant $C$ such that
\begin{equation}\label{main:count-bound}
             T(A)\ge P^2
                 \exp[-C\lambda^4(\log(2\lambda))^2].
\end{equation}
\end{theorem}

All new auxiliary estimates are proved below. We quote only Bohr-set
regularization and a standard local form of Chang's theorem, stated
precisely in Section~\ref{prelim:section}. The Fourier lifting,
unbalancing, sifting, and density-increment steps are included so that
the proof does not depend on any additional structural proposition.

\section{Notation and standard Bohr-set facts}
\label{prelim:section}

Throughout, $G$ is a finite abelian group written additively, and
$\m$ is uniform probability measure on $G$. All logarithms are natural.
For a function $f:G\to\mathbb C$ write
\[
 \E f=\frac1{|G|}\sum_{x\in G}f(x),\qquad
 \|f\|_p=(\E|f|^p)^{1/p},\qquad
 \ip fg=\E f\overline g.
\]
We use the supremum norm for $p=\infty$. A probability density is a
nonnegative function of mean one. For nonempty $U\subseteq G$ put
\[
 \mu_U=\frac{1_U}{\m(U)},\qquad
 \E_{u\in U}F(u)=\frac1{|U|}\sum_{u\in U}F(u).
\]
Define
\[
 f*g(x)=\E_y f(y)g(x-y),\qquad
 f\circ g(x)=\E_y f(y)g(x+y),\qquad
 \tau_t f(x)=f(x-t).
\]
We apply correlation notation only to real-valued functions. For a
probability density $\nu$, put
$\|f\|_{L^p(\nu)}=(\E |f|^p\nu)^{1/p}$.

Characters take values in the unit circle. Our Fourier transform is
\[
 \widehat f(\chi)=\E_xf(x)\overline{\chi(x)}
                \qquad(\chi\in\widehat G).
\]
Thus $\widehat{f*g}=\widehat f\,\widehat g$, and, for real $f$,
$\widehat{f\circ f}=|\widehat f|^2$. Fourier inversion and Parseval
use unnormalized sums over $\widehat G$. In particular, products of
functions with nonnegative Fourier coefficients again have
nonnegative Fourier coefficients.

The notation $X\ll Y$ means $X\le CY$ for an absolute constant
$C$, unless a dependence is indicated. Constants denoted by $c,C$ may
change between occurrences. Constants described as sufficiently small
or large are chosen independently of all group sizes and densities.

\subsection{Bohr sets}
For a finite set $\Gamma\subseteq\widehat G$ and $r>0$, put
\[
 B(\Gamma,r)=\{x\in G:|1-\chi(x)|\le r
                         \text{ for all }\chi\in\Gamma\}.
\]
Its rank and radius are $|\Gamma|$ and $r$; these data are regarded
as part of the Bohr set. Write $B_t=B(\Gamma,tr)$.
An empty frequency set may be padded by the trivial character, so
we may take all ranks to be at least one. The triangle inequality gives
\begin{equation}\label{prelim:addition}
                         B_s+B_t\subseteq B_{s+t}.
\end{equation}
A Bohr set of rank $d$ is regular if
\[
 (1-12d|t|)|B|\le |B_{1+t}|\le(1+12d|t|)|B|
                         \qquad(|t|\le1/(12d)).
\]

\begin{lemma}[Regularization]\label{prelim:regularity}
Every Bohr set $B(\Gamma,r)$ has a regular dilate $B(\Gamma,r')$
with $r/2\le r'\le r$.
\end{lemma}

This standard form of the regularity lemma is
\cite[Lemma 4.4]{SS}; the chordal convention above agrees with that
reference. A regular shrink at scale $t\le1$ can therefore be chosen
with radius in $[tr/2,tr]$.

\begin{lemma}\label{prelim:bohr-size}
If $B=B(\Gamma,r)$ has rank $d$ and $0<r\le1$, then
\begin{equation}\label{prelim:volume}
                         \m(B)\ge(r/8)^d.
\end{equation}
\end{lemma}
\begin{proof}
Partition the unit circle into $m=\lceil2\pi/r\rceil$ arcs of equal
length, and partition $G$ according to the arcs containing its
$d$ character values. Some cell contains at least $|G|/m^d$ points.
Fix a point in that cell. Subtracting it from all points of the cell
gives distinct elements of $B$, because two values in one arc have
chordal distance at most $2\pi/m\le r$. Finally $m\le8/r$.
\end{proof}

If multiplication by an integer $k$ is an automorphism of $G$, then
$k\cdot B$ is a Bohr set of the same rank and radius, on the characters
$x\mapsto\chi(k^{-1}x)$. It is regular whenever $B$ is regular.
In particular, in an odd-order group, $2\cdot B$ is regular with the
same parameters and is contained in $B_2$.

\subsection{Local Chang}
The following consequence of the local form of Chang's theorem is
the only Fourier-analytic structural result that we quote.

\begin{lemma}[Local Chang]\label{prelim:local-chang}
Let $J=B(\Gamma,r)$ be a regular Bohr set of rank $d\ge1$, let
$\varnothing\ne T\subseteq J$, and let $0<\eta\le1$.
Put $q=\log(2|J|/|T|)$. There are a set of characters $\Lambda$ and
a radius $0<r'\le r$ such that
\[
 |\Lambda|\ll q,\qquad r'\gg\frac{r\eta}{d^2q},
\]
and
\begin{equation}\label{prelim:annihilation}
 |1-\chi(x)|\le\eta
 \quad\text{whenever}\quad
 |\widehat{\mu_T}(\chi)|\ge1/2,
 \quad x\in B(\Gamma\cup\Lambda,r').
\end{equation}
\end{lemma}

This is the fixed-threshold case of
\cite[Proposition 5.3]{SS}, which records Sanders's local Chang
theorem \cite[Proposition 4.2]{Sanders}. One may apply the cited
statement at threshold $1/3$ to include equality at $1/2$ in
\eqref{prelim:annihilation}. Shrinking the radius to at most $r$
changes only the absolute constant. Any further shrink preserves
\eqref{prelim:annihilation}, so Lemma~\ref{prelim:regularity} may
be used to make the output regular at a further factor-two cost.

\section{Almost-periodicity of a maximizing convolution}
\label{ap:section}

We prove a local almost-periodicity statement for a convolution chosen
by maximizing its squared norm with a penalty depending on the size of
the averaging set. The proof uses the common-sample argument of
Croot and Sisask \cite{CS}. Its auxiliary moment estimate is obtained
from a nonnegative expansion into rectangles, as in the sifting
arguments of \cite{KM,KLM}. We include the complete argument, including
the elementary sampling estimate.

Throughout this section, all norms and convolutions use normalized
counting measure on a finite abelian group $G$. For a nonempty set $U$,
write $F_U=f*\mu_U$, and put $\tau_tg(x)=g(x-t)$.
For a function $b:\Omega\to[0,\infty)$ and a nonempty
$U\subseteq\Omega$, write $b_U=\max_{u\in U}b(u)$.

\begin{proposition}[Local almost-periodicity]\label{ap:main}
There are absolute constants $C_0,C_1>0$ with the following property.
Let $f:G\to[0,\infty)$ be nonzero, let $\Omega\subseteq G$ be
nonempty, and let $b:\Omega\to[0,\infty)$. For $K>0$, choose a
nonempty set $A\subseteq\Omega$ attaining
\begin{equation}\label{ap:potential}
 \Phi=
 \max_{\varnothing\ne U\subseteq\Omega}
 \left(\frac{|U|}{|\Omega|}\right)^{1/K}
 e^{-b_U}\|F_U\|_2^2.
\end{equation}
Define
\[
 \mathcal D(z)=\max_{u\in\Omega}f(z-u),
 \qquad
 R=1+\log\frac{\|\mathcal D\|_2^2}{\Phi}.
\]
Let $0<\eps\le1/2$, and suppose that $K\ge C_0R\eps^{-4}$.
If a nonempty set $S\subseteq G$ satisfies
\begin{equation}\label{ap:room}
 A+S-S\subseteq\Omega,
 \qquad
 b_{A+S-S}\le b_A+10^{-4}\eps^2,
\end{equation}
then there is a nonempty $T\subseteq S$ such that
\begin{equation}\label{ap:period-density}
 \log\frac{|S|}{|T|}
 \le C_1KR\log\frac{2R}{\eps}
\end{equation}
and
\begin{equation}\label{ap:period-error}
 \|\tau_tF_A-F_A\|_2^2
 \le\eps^2\|F_A\|_2^2
 \qquad(t\in T-T).
\end{equation}
\end{proposition}

The nonnegativity assumption on $f$ is essential to the rectangle
expansion below. No small-doubling assumption on a prescribed set
occurs in the proposition; instead, $A$ is a maximizer of
\eqref{ap:potential}.

\subsection{Maximality and a rectangle moment estimate}

We first record the consequences of maximality that will be used
throughout the proof. Multiplying $f$ by a positive constant changes
both $\Phi$ and $\|\mathcal D\|_2^2$ by the same factor. We may
therefore normalize
\[
 n=|A|,\qquad F=F_A,\qquad \|F\|_2^2=1.
\]
All quantities below, including $\Phi$, refer to this normalization.
Maximality gives
\begin{equation}\label{ap:maximality}
 \log\|F_U\|_2^2
 \le \frac1K\log\frac n{|U|}+b_U-b_A
 \qquad(\varnothing\ne U\subseteq\Omega).
\end{equation}
Since $\mathcal D\ge F$ pointwise, we have
$\|\mathcal D\|_2^2\ge1$. Also
$\Phi=(n/|\Omega|)^{1/K}e^{-b_A}\le1$. It follows that $R\ge1$ and
\begin{equation}\label{ap:ambient}
 \log\frac{|\Omega|}{n}\le K(R-1),
 \qquad
 \|\mathcal D\|_2^2=e^{R-1}\Phi\le e^{R-1}.
\end{equation}
In particular, the hypothesis on $K$ implies $K\ge1$.

Put
\[
 W(t)=\E_z f(z-t)f(z).
\]
This function is nonnegative and even. If $X,Y\subseteq\Omega$ are
nonempty and $t\in G$, define
\[
 V_t(x,y)=W(x+t-y)\qquad(x\in X,\ y\in Y).
\]
Then
\begin{equation}\label{ap:kernel-identity}
 \E_{x\in X,y\in Y}V_t(x,y)
 =\ip{\tau_tF_X}{F_Y}.
\end{equation}
Averages over indicated sets are uniform and their variables
independent.

\begin{lemma}[Rectangle moment estimate]\label{ap:rectangle}
Let $X,Y\subseteq\Omega$ be nonempty, let $t\in G$, and let $m\ge2$
be an integer. Suppose that $M\ge e^{-R}$ and that
\[
 \ip{\tau_tF_U}{F_{U'}}\le M
\]
whenever $U\subseteq X$, $U'\subseteq Y$ are nonempty and
\[
 \frac{|U||U'|}{|X||Y|}\ge e^{-10Rm}.
\]
Then
\begin{equation}\label{ap:moment-bound}
 \left(\E_{x\in X,y\in Y}V_t(x,y)^m\right)^{1/m}
 \le M+e^{-7Rm}.
\end{equation}
\end{lemma}

\begin{proof}
The identity
\[
 V_t(x,y)=\E_z f(z-t-x)f(z-y)
\]
expresses $V_t$ as a nonnegative combination of rectangle indicators.
Indeed, a nonnegative function on a finite set is a nonnegative
linear combination of its superlevel-set indicators, with total
coefficient weight equal to its maximum. For each $z$, the total
coefficient weight in the product above is therefore at most
$\mathcal D(z-t)\mathcal D(z)$. After averaging over $z$, the
total coefficient weight is at most
\[
 \E_z\mathcal D(z-t)\mathcal D(z)
 \le\|\mathcal D\|_2^2\le e^{R-1}\le e^{2R}.
\]
In particular, $0\le V_t\le e^{2R}$. Products of rectangle indicators
are rectangle indicators, so $V_t^{m-1}$ has such an expansion with
total coefficient weight at most $e^{2R(m-1)}$.

Consider $\E(V_t-M)V_t^{m-1}$. Every rectangle of relative area at
least $e^{-10Rm}$ contributes a nonpositive amount, by the
hypothesis and \eqref{ap:kernel-identity}. On each remaining rectangle,
the positive contribution is at most $e^{2R}e^{-10Rm}$.
Summing its coefficient weights gives
\[
 \E V_t^m-M\E V_t^{m-1}\le e^{-8Rm}.
\]
If $v=(\E V_t^m)^{1/m}$, H\"older's inequality yields
\[
 v^m\le Mv^{m-1}+e^{-8Rm}.
\]
For $v>M$, division by $v^{m-1}\ge M^{m-1}\ge e^{-R(m-1)}$ gives
$v-M\le e^{-7Rm}$; for $v\le M$ the conclusion is immediate.
\end{proof}

\subsection{Popular differences and a test for almost-periods}

Set
\begin{equation}\label{ap:parameters}
 \eta=\eps^2/2,\qquad c=10^{-8},\qquad
 \lambda_r=10^{-10}Kr^2/R,\qquad
 m_r=\lfloor cKr/R\rfloor
 \quad(\eta\le r\le R).
\end{equation}
We choose $C_0$ sufficiently large that
\begin{equation}\label{ap:large-constant}
                         K\eta^2/R\ge10^{20}.
\end{equation}
For example, $C_0\ge10^{32}$ suffices for all the numerical
inequalities below. In particular,
\begin{equation}\label{ap:margins}
 m_r\ge2,\qquad m_r\eta\ge10^{10},\qquad
 m_rr\ge50\lambda_r,\qquad \lambda_r\ge10^{10}.
\end{equation}
To verify these bounds, use
$m_r\ge(c/2)Kr/R$, which follows immediately from
\eqref{ap:large-constant} and $r\ge\eta$.

For $a\in A$ write $f_a(z)=f(z-a)$. We claim
\begin{equation}\label{ap:deletion}
                         \ip{f_a}{F}\ge1-\frac1{2K}.
\end{equation}
The case $n=1$ is immediate. Otherwise, deleting $a$ from $A$,
using $b_{A\setminus\{a\}}\le b_A$ in \eqref{ap:maximality}, and
expanding the square gives
\[
 1+\frac{2(1-\ip{f_a}{F})}{n-1}
 \le
 \left\|F+\frac{F-f_a}{n-1}\right\|_2^2
 =\|F_{A\setminus\{a\}}\|_2^2
 \le
 \left(1+\frac1{n-1}\right)^{1/K}
 \le1+\frac1{K(n-1)}.
\]
The last inequality uses $K\ge1$ and concavity.
This proves \eqref{ap:deletion}.

Consequently, if $U\subseteq A$ is nonempty and
$|U|\ge ne^{-10Rm_r}$, then
\begin{equation}\label{ap:subset-stability}
 \|F_U\|_2^2\le e^{10cr},
 \qquad
 \|F_U-F\|_2^2\le e^{10cr}-1+\frac1K.
\end{equation}
The first bound follows from \eqref{ap:maximality}; for the second,
average \eqref{ap:deletion} over $U$ and expand the squared norm.
When $r=\eta$, the second bound is at most $10^{-6}\eta$.

Define
\[
 \Omega_0=A+S-S,\qquad
 B=\{t\in G:W(t)\ge1-\eta/10\},\qquad
 p(x)=\frac1n\sum_{a\in A}1_B(x-a).
\]
The set $B$ is symmetric. Put
\begin{equation}\label{ap:popular-sets}
 A'=\{a\in A:p(a)\ge .99\},\qquad
 D_r=\{x\in\Omega_0:p(x)\ge e^{-\lambda_r}\}.
\end{equation}

\begin{lemma}\label{ap:popular}
The sets above have the following properties:
\begin{enumerate}
\item $|A'|\ge .98n$;
\item $|D_r|\le ne^{Kr}$ for every $\eta\le r\le R$;
\item if $|(A+t)\cap D_\eta|\ge n/2$, then
      $\|\tau_tF-F\|_2^2\le2\eta$.
\end{enumerate}
\end{lemma}

\begin{proof}
First take $X=Y=A$, $t=0$, and $m=m_\eta$ in
Lemma~\ref{ap:rectangle}. On every eligible rectangle, both side
sets have size at least $ne^{-10Rm}$. Thus
\eqref{ap:subset-stability} and Cauchy--Schwarz allow
$M=e^{10c\eta}$. Since $\E V_0=\|F\|_2^2=1$, we obtain
\[
 1\le v:=(\E V_0^m)^{1/m}\le1+10^{-6}\eta.
\]
For any nonnegative number $x$,
$(x-v)_+\le x^m/(mv^{m-1})$. Hence, by
\eqref{ap:margins},
\[
 \E(1-V_0)_+=\E(V_0-1)_+
 \le v-1+v/m\le2\cdot10^{-6}\eta.
\]
It follows that
$\Prob(V_0<1-\eta/10)\le2\cdot10^{-5}$.
Equivalently,
$\E_{a\in A}(1-p(a))\le2\cdot10^{-5}$, so
$|A\setminus A'|\le .002n$. This proves the first assertion.

We next prove the third assertion. Suppose that
$\|\tau_tF-F\|_2>\sqrt{2\eta}$. On every rectangle eligible for
Lemma~\ref{ap:rectangle}, with $X=Y=A$ and $m=m_\eta$,
\eqref{ap:subset-stability} and the triangle inequality give
\[
 \|\tau_tF_U-F_{U'}\|_2
 \ge(\sqrt2-.002)\sqrt\eta.
\]
Expanding the square, and using
$\|F_U\|_2^2,\|F_{U'}\|_2^2\le e^{10c\eta}$, gives
\[
 \ip{\tau_tF_U}{F_{U'}}\le1-\eta/2.
\]
Lemma~\ref{ap:rectangle} therefore implies
$(\E V_t^m)^{1/m}\le1-.4\eta$. Markov's inequality and
\eqref{ap:margins} now give
\begin{align}
 \E_{x\in A}p(x+t)
 &=\Prob_{x,y\in A}(V_t(x,y)\ge1-\eta/10)\notag\\
 &\le
 \left(\frac{1-.4\eta}{1-\eta/10}\right)^m
 \le e^{-.3m\eta}\le e^{-2\lambda_\eta}.
 \label{ap:period-test}
\end{align}
If $|(A+t)\cap D_\eta|\ge n/2$, the left side is at least
$e^{-\lambda_\eta}/2$, contradicting
\eqref{ap:period-test}. Here $\lambda_\eta\ge10^{10}$ ensures
$e^{-\lambda_\eta}/2>e^{-2\lambda_\eta}$.

It remains to bound $|D_r|$. Suppose, to the contrary, that
$|D_r|>ne^{Kr}$. Apply Lemma~\ref{ap:rectangle} with
$X=D_r$, $Y=A$, $t=0$, and $m=m_r$. Every eligible rectangle
$U\times U'$ has
\[
 |U|>ne^{(1-10c)Kr},
 \qquad
 |U'|\ge ne^{-10Rm}.
\]
Since $U\subseteq\Omega_0$, the boundary condition
\eqref{ap:room} and maximality give
\[
 \log\|F_U\|_2^2
 \le-(1-10c)r+2\cdot10^{-4}\eta
 \le-.9r.
\]
Also $\log\|F_{U'}\|_2^2\le10cr$ by
\eqref{ap:subset-stability}. Cauchy--Schwarz thus permits
$M=e^{-.25r}$ in Lemma~\ref{ap:rectangle}; this is at least
$e^{-R}$ since $r\le R$. By \eqref{ap:large-constant},
\[
 (\E V_0^m)^{1/m}\le e^{-.25r}+e^{-7Rm}\le e^{-.20r}.
\]
Therefore, using $\eta\le r$ and \eqref{ap:margins},
\[
 e^{-\lambda_r}
 \le \E_{x\in D_r}p(x)
 \le
 \left(\frac{e^{-.20r}}{1-\eta/10}\right)^m
 \le e^{-.08mr}
 <e^{-\lambda_r}.
\]
This contradiction proves the second assertion.
\end{proof}

\subsection{Repeated sampling}

We use only the following elementary estimate for sampling without
replacement.

\begin{lemma}[A majority estimate]\label{ap:sampling}
Let $V\subseteq U$ be finite sets with $U$ nonempty and
$|V|/|U|=p$. If $C$ is a uniformly chosen $k$-element subset of
$U$, where $1\le k\le|U|$, then
\[
 \Prob\bigl(|C\cap V|\ge k/2\bigr)\le2^k p^{k/2}.
\]
\end{lemma}

\begin{proof}
Choose a uniformly random ordering of $C$. For any prescribed
$r=\lceil k/2\rceil$ positions, the probability that all their
entries lie in $V$ is at most $p^r$: sampling without replacement
gives the product of ratios $(|V|-j)/(|U|-j)$, each at most $p$.
If $|V|<r$ the probability is zero. A union bound over the
$\binom{k}{r}\le2^k$ choices of positions gives the result.
\end{proof}

For a $k$-element set $C$ define
\[
 B_C=
 \left\{x\in G:\frac1k\sum_{c\in C}1_B(x-c)\ge\frac12\right\}.
\]
The essential equivariance identity is
\begin{equation}\label{ap:equivariance}
                         B_{C+t}=B_C+t.
\end{equation}

Let $X\subseteq\Omega_0$ satisfy $|A\cap X|\ge .9n$, and suppose
$10^4\le k\le n/4$. Choose $C$ uniformly from
$\binom{A\cap X}{k}$. If $x\in A'$, at most $.01n$ elements of
$A\cap X$ fail the test $x-c\in B$. If
$x\in\Omega_0\setminus D_r$, fewer than $ne^{-\lambda_r}$
elements pass that test. Lemma~\ref{ap:sampling} and
$\lambda_r\ge10^{10}$ imply
\begin{align}
 \Prob(x\notin B_C)&\le e^{-k/300}
                       &&(x\in A'),\label{ap:miss}\\
 \Prob(x\in B_C)&\le e^{-k\lambda_r/300}
                       &&(x\in\Omega_0\setminus D_r).
                       \label{ap:false-positive}
\end{align}
For the first bound, use a failure density at most $1/90$.
For the second, use a passing density at most
$e^{-\lambda_r}/.9$ in the majority estimate.

Call $C$ an approximation to $A$ in $X$ at scale $r$ if
\begin{equation}\label{ap:good-sample}
 |(X\cap A')\setminus B_C|\le e^{-k/600}n,
 \qquad
 |(X\cap B_C)\setminus D_r|\le .01n.
\end{equation}
If
\begin{equation}\label{ap:sample-condition}
                         |X|e^{-k\lambda_r/300}\le .001n,
\end{equation}
then summing \eqref{ap:miss}--\eqref{ap:false-positive} and
applying Markov's inequality gives
\begin{equation}\label{ap:good-probability}
 \Prob_{C\in\binom{A\cap X}{k}}
 (C\text{ approximates }A\text{ in }X)
 \ge1-e^{-k/600}-.1\ge\tfrac12.
\end{equation}
Notice that the false-positive estimate is needed only inside
$\Omega_0$, since every tested set $X$ is contained there.

\begin{proof}[Proof of Proposition~\ref{ap:main}]
Continue with the normalization and notation above. Initially set
\[
                         Y=A-S,\qquad T=S.
\]
Then $A\subseteq Y+t\subseteq\Omega_0$ for every $t\in T$.
Also $|S|\le|Y|\le|\Omega|$: the first inequality follows by
fixing an element of $A$, and the second by translating $Y$ by
any element of $S$.

Suppose at some stage that $Y\subseteq A-S$, $T\subseteq S$ is
nonempty, and $|A\cap(Y+t)|\ge .9n$ for every $t\in T$.
Assume also that \eqref{ap:sample-condition} holds with $X=Y+t$.
Choose $C$ uniformly from $\binom Yk$. For each fixed $t\in T$,
\eqref{ap:good-probability} gives
\begin{align*}
 &\Prob(C+t\text{ approximates }A\text{ in }Y+t)\\
 &\hspace{12mm}\ge
 \frac12\frac{\binom{|A\cap(Y+t)|}{k}}{\binom{|Y|}{k}}
 \ge\frac12\left(\frac{.65n}{|Y|}\right)^k
 \ge\left(\frac n{2|Y|}\right)^k.
\end{align*}
Here $k\le n/4$ bounds each factor in the binomial ratio, and
$k\ge10^4$ gives the final inequality. By averaging, some $C$
has a nonempty set
\[
 T'=\{t\in T:C+t\text{ approximates }A\text{ in }Y+t\}
\]
with
\begin{equation}\label{ap:selection-cost}
                         |T'|\ge
                         \left(\frac n{2|Y|}\right)^k|T|.
\end{equation}
Set $Y'=Y\cap B_C$. By \eqref{ap:equivariance} and
\eqref{ap:good-sample}, for every $t\in T'$,
\begin{align}
 |A'\setminus(Y'+t)|
 &\le |A'\setminus(Y+t)|+e^{-k/600}n,\label{ap:retained}\\
 |(Y'+t)\setminus D_r|&\le .01n.\label{ap:outside}
\end{align}
In particular, Lemma~\ref{ap:popular} gives
\begin{equation}\label{ap:candidate-size}
                         |Y'|\le2ne^{Kr}.
\end{equation}
Both $Y'\subseteq A-S$ and $T'\subseteq S$ continue to hold.

We now specify the scales and sample sizes:
\[
 \ell=\lceil\log_2(R/\eta)\rceil,\qquad
 r_i=\max(2^{-i}R,\eta),\qquad
 k_i=\left\lceil10^{15}R/r_i\right\rceil
 \quad(0\le i\le\ell).
\]
If some $k_i>n/4$, then $n\le8\cdot10^{15}R/\eta$.
By \eqref{ap:ambient},
\[
 \log|S|\le KR+\log(8\cdot10^{15}R/\eta)
 \ll KR\log(2R/\eps).
\]
In this case any singleton $T\subseteq S$ satisfies the proposition.

Otherwise all the indicated samples are permissible. Initially,
$|Y|\le ne^{KR}$ by \eqref{ap:ambient}, while
\[
                         k_0\lambda_R/300\ge300KR.
\]
At each later stage, \eqref{ap:candidate-size} and
$r_{i-1}\le2r_i$ give
\[
 |Y|\le2ne^{2Kr_i},\qquad
 k_i\lambda_{r_i}/300\ge300Kr_i.
\]
These inequalities verify \eqref{ap:sample-condition} at every
stage. Also $k_i\ge10^{14}2^i$, including the final truncated
scale, so
\[
                         \sum_{i=0}^{\ell}e^{-k_i/600}<.01.
\]
Initially $A'\subseteq Y+t$ for every $t\in T$. Thus
\eqref{ap:retained}, together with $|A'|\ge .98n$, shows that
$|A\cap(Y+t)|\ge .9n$ remains valid throughout the procedure.

The first selection in \eqref{ap:selection-cost} costs at most
$O(KR)$ in $\log(|S|/|T|)$. Each later selection also costs
$O(KR)$, since
\[
 k_i\log\frac{2|Y|}{n}
 \le k_i(\log4+2Kr_i)\ll KR.
\]
There are $\ell+1\ll\log(2R/\eps)$ selections. This proves
\eqref{ap:period-density}.

Let $Y,T$ be the final sets. For $t_1,t_2\in T$, at least
$.9n$ elements $a\in A$ belong to $Y+t_2$, and each such
$a$ has $a+t_1-t_2\in Y+t_1$. By \eqref{ap:outside}, at most
$.01n$ of these images lie outside $D_\eta$. Consequently
\[
                         |(A+t_1-t_2)\cap D_\eta|\ge .89n.
\]
Lemma~\ref{ap:popular} gives
$\|\tau_{t_1-t_2}F-F\|_2^2\le2\eta=\eps^2$.
Undoing the initial normalization proves
\eqref{ap:period-error}.
\end{proof}

\section{From local energy to a density increment}
\label{smooth:section}

The following proposition converts a fixed local energy surplus into a
density gain. The rank bound is proportional to the logarithm of that
gain. We successively smooth the function while halving the permitted
logarithm of its supremum, and retain only the last Bohr set.

\begin{proposition}\label{smooth:local}
Fix $0<\delta_0\le1$ and $C_s\ge1$. There are constants $C,L_0\ge1$,
depending only on $\delta_0,C_s$, with the following property.
Let $L\ge L_0$, $1\le d\le L^5$, and $\tau=L^{-12}$. Let $B$ and
$E=B(\Gamma_E,r_E)$ be regular Bohr sets of rank at most $d$, where
$0<r_E\le1$, and suppose that
\begin{equation}\label{smooth:nesting}
                         E_2\subseteq B_{\tau/2}.
\end{equation}
Write $\beta=\m(B)$. Let $h_0\ge0$ be a probability density supported
on $B$, with
\begin{equation}\label{smooth:height-input}
                         \beta\|h_0\|_\infty\le e^{2L}.
\end{equation}
Suppose that a nonempty set $Y\subseteq E$ satisfies
\begin{equation}\label{smooth:seed-input}
 \beta\|h_0*\mu_Y\|_2^2\ge1+\delta_0,
 \qquad
 \log\frac{|E|}{|Y|}\le C_sL^2.
\end{equation}
Then there are a regular Bohr set $D\subseteq E_{L^{-40}}$ and
$\sigma\ge(1+\delta_0)^{1/4}$ such that
\begin{align}
 \beta\|h_0*\mu_D\|_\infty&\ge\sigma,\label{smooth:gain}\\
 \operatorname{rk}D&\le d+CL^2\log(2L)\log\sigma,\label{smooth:rank}\\
 \operatorname{rad}D&\ge r_EL^{-70}.\label{smooth:radius}
\end{align}
The frequency set of $D$ may be taken to contain $\Gamma_E$.
\end{proposition}

\begin{proof}
All constants in this proof may depend on $\delta_0,C_s$. An empty
$\Gamma_E$ may be padded by the trivial character, since $d\ge1$.
Set
\[
 \gamma=\log(1+\delta_0),\qquad K=K_0L^2,\qquad
 \Omega=E_{1+\tau},
\]
where $K_0$ is a sufficiently large constant. For $x\in\Omega$ define
\[
 v(x)=\frac1{r_E}\max_{\chi\in\Gamma_E}|1-\chi(x)|,
 \qquad b(x)=L^{20}(v(x)-1)_+.
\]
For a nonempty $U\subseteq\Omega$, write $b_U=\max_{x\in U}b(x)$.
For any probability density $h$ put
\begin{equation}\label{smooth:potential}
 \mathcal P(h)=
 \max_{\varnothing\ne U\subseteq\Omega}
 \left(\frac{|U|}{|\Omega|}\right)^{1/K}
 e^{-b_U}\,\beta\|h*\mu_U\|_2^2.
\end{equation}
We will use the elementary bound
\begin{equation}\label{smooth:potential-upper}
                         \mathcal P(h)\le\beta\|h\|_\infty.
\end{equation}
Indeed, $h*\mu_U$ has mean one and supremum at most $\|h\|_\infty$,
and both penalties in \eqref{smooth:potential} are at most one.

Since $Y\subseteq E$, we have $b_Y=0$. Regularity of $E$ gives
$\log(|\Omega|/|E|)=O(d\tau)$. Thus \eqref{smooth:seed-input} and a
sufficiently large choice of $K_0$ give
\begin{equation}\label{smooth:initial-potential}
 \log\mathcal P(h_0)
 \ge \gamma-\frac{C_sL^2+O(d\tau)}K
 \ge\frac{3\gamma}{4}.
\end{equation}

For $j\ge0$ set
\begin{equation}\label{smooth:schedule}
 H_j=2L\,2^{-j},\qquad
 \eta_j=\eta_*2^{-j/2},\qquad
 \eta_*=\frac{\gamma}{100}.
\end{equation}
These choices satisfy
\begin{equation}\label{smooth:error-budget}
 -\sum_{j\ge0}\log(1-\eta_j)<\frac{\gamma}{8}.
\end{equation}
We first prove that whenever
\begin{equation}\label{smooth:stage-assumptions}
 \begin{gathered}
 H_j>\gamma/2,\qquad h=h_0*\pi,\qquad
 \operatorname{supp}\pi\subseteq E_{jL^{-40}},\\
 \beta\|h\|_\infty\le e^{H_j},
 \qquad \mathcal P(h)\ge e^{5\gamma/8},
 \end{gathered}
\end{equation}
where $\pi$ is a probability density, there is a regular Bohr set
$D_j\subseteq E_{L^{-40}}$ such that
\begin{align}
 \mathcal P(h*\mu_{D_j})&\ge(1-\eta_j)\mathcal P(h),
       \label{smooth:step-preservation}\\
 \operatorname{rk}D_j&\le
 d+CK\max(1,H_j)\log(2L),
       \label{smooth:step-rank}\\
 \operatorname{rad}D_j&\ge r_EL^{-70}.
       \label{smooth:step-radius}
\end{align}

Choose a set $Z$ attaining the maximum in \eqref{smooth:potential}.
The bounds $\mathcal P(h)>1$ and
$\beta\|h*\mu_Z\|_2^2\le\beta\|h\|_\infty\le e^{H_j}$ imply
$b_Z\le H_j$. Hence
\begin{equation}\label{smooth:maximizer-location}
                         Z\subseteq E_{1+H_jL^{-20}}.
\end{equation}
By Lemma~\ref{prelim:regularity}, there is a regular Bohr set $J$ on
$\Gamma_E$ with radius in
$[r_EL^{-40}/16,r_EL^{-40}/8]$. In particular,
$J-J\subseteq E_{L^{-40}/4}$. The triangle inequality for
$|1-\chi(x)|$ gives
\begin{equation}\label{smooth:boundary}
 J-J+Z\subseteq\Omega,\qquad
 b_{J-J+Z}\le b_Z+\frac14L^{-20}.
\end{equation}
For the containment, use $H_j\le2L$ and
$2L^{-19}+\frac14L^{-40}\le\tau$.

Define the envelope
\[
                         W(z)=\max_{u\in\Omega}h(z-u).
\]
Since $H_j>\gamma/2$, we have $j=O(\log(2L))$. It follows that
$\Omega+E_{jL^{-40}}\subseteq E_2$ when $L_0$ is sufficiently large.
By \eqref{smooth:nesting} and \eqref{smooth:stage-assumptions},
\[
 \operatorname{supp}W
 \subseteq B+\Omega+\operatorname{supp}\pi
 \subseteq B+E_2
 \subseteq B_{1+\tau/2}.
\]
Since $\|W\|_\infty\le\|h\|_\infty$, regularity of $B$ gives
\begin{equation}\label{smooth:envelope}
 \beta\|W\|_2^2
 \le e^{2H_j}\frac{\m(B_{1+\tau/2})}{\m(B)}
 \le e^{2H_j}\bigl(1+O(d\tau)\bigr).
\end{equation}
The parameter appearing in Proposition~\ref{ap:main} is therefore
\begin{equation}\label{smooth:local-parameter}
 R_j=1+\log\frac{\beta\|W\|_2^2}{\mathcal P(h)}
 \le 4\max(1,H_j).
\end{equation}
Here $R_j\ge1$, since $W\ge h*\mu_Z$ and
$\mathcal P(h)\le\beta\|h*\mu_Z\|_2^2$.

We apply Proposition~\ref{ap:main} with $S=J$ and
$\varepsilon_j^2=\eta_j$. Its hypotheses follow from
\eqref{smooth:boundary} and the geometric schedule. More explicitly,
\[
 R_j\varepsilon_j^{-4}
 =\frac{R_j}{\eta_j^2}
 \ll \frac{L}{\eta_*^2}
       \frac{\max(1,H_j)}{H_j}
 \ll L,
\]
because $H_j>\gamma/2$. Thus $K=K_0L^2$ is sufficiently large.
Moreover,
$\eta_j=\eta_*\sqrt{H_j/(2L)}\gg L^{-1/2}$, so that
$\frac14L^{-20}\le10^{-4}\varepsilon_j^2$ after increasing $L_0$.
The proposition supplies a nonempty $T\subseteq J$ such that, writing
\[
             q_j=\log\frac{2|J|}{|T|},
             \qquad V=\sqrt\beta\,h*\mu_Z,
\]
we have
\begin{align}
 q_j&\ll KR_j\log\frac{2R_j}{\varepsilon_j}
      \ll K\max(1,H_j)\log(2L),
       \label{smooth:period-cost}\\
 \|\tau_tV-V\|_2^2&\le\eta_j\|V\|_2^2
                  \qquad(t\in T-T).
       \label{smooth:period-error}
\end{align}
The last estimate in \eqref{smooth:period-cost} follows from
$R_j\ll H_j$ and
$\varepsilon_j=\sqrt{\eta_*}(H_j/(2L))^{1/4}$; in particular
$2R_j/\varepsilon_j\ll L$.

Average \eqref{smooth:period-error} over independent uniform
$s,t\in T$ and use Parseval. We obtain
\[
 \sum_{\chi\in\widehat G}|\widehat V(\chi)|^2
       \bigl(1-|\widehat{\mu_T}(\chi)|^2\bigr)
 \le\frac{\eta_j}{2}\|V\|_2^2.
\]
Consequently, the set
\[
 \Delta=\{\chi\in\widehat G:
                   |\widehat{\mu_T}(\chi)|\ge1/2\}
\]
carries at least $(1-2\eta_j/3)\|V\|_2^2$ of the Fourier energy.
Apply Lemma~\ref{prelim:local-chang} to $T\subseteq J$, with
annihilation tolerance $\eta_j/10$. It gives a set $\Lambda_j$ of
$O(q_j)$ additional characters and a Bohr set on
$\Gamma_E\cup\Lambda_j$ with radius at least
\[
                 c\,\frac{r_EL^{-40}\eta_j}{d^2q_j}
\]
on which every $\chi\in\Delta$ satisfies
$|1-\chi(x)|\le\eta_j/10$.
Shrink its radius if necessary to at most $r_EL^{-40}/10$ and then
regularize within a factor two, obtaining $D_j\subseteq E_{L^{-40}}$.
These operations preserve the displayed radius lower bound up to an
absolute factor.

The frequency bound \eqref{smooth:step-rank} follows from
\eqref{smooth:period-cost}. For the radius, we have
$q_j\ll L^3\log(2L)$ and $\eta_j\gg L^{-1/2}$. For sufficiently
large $L$ these imply $q_j\le L^4$ and $\eta_j\ge L^{-1}$.
Since $d^2\le L^{10}$, the retained radius is
$\gg r_EL^{-55}\ge r_EL^{-70}$, proving
\eqref{smooth:step-radius}.

On $\Delta$, the annihilation estimate gives
$|\widehat{\mu_{D_j}}|\ge1-\eta_j/10$. Therefore
\[
 \|V*\mu_{D_j}\|_2^2
 \ge(1-2\eta_j/3)(1-\eta_j/10)^2\|V\|_2^2
 \ge(1-\eta_j)\|V\|_2^2.
\]
Keeping $Z$ as a candidate in \eqref{smooth:potential} proves
\eqref{smooth:step-preservation}.

We now perform the iteration. Initially take $h=h_0$ and
$\pi=\mu_{\{0\}}$. The required bounds follow from
\eqref{smooth:height-input} and \eqref{smooth:initial-potential}.
At stage $j$, construct $D_j$ as above. If
\[
                    \beta\|h*\mu_{D_j}\|_\infty>e^{H_j/2},
\]
stop and set $D=D_j$, $\sigma=e^{H_j/2}$.
Otherwise replace $h$ by $h*\mu_{D_j}$ and continue to stage $j+1$.
The support of $\pi$ grows by at most $E_{L^{-40}}$, and the
logarithmic height bound halves. By
\eqref{smooth:initial-potential}, \eqref{smooth:error-budget}, and
\eqref{smooth:step-preservation}, every reached stage satisfies
$\mathcal P(h)\ge e^{5\gamma/8}$.
Thus the iteration cannot reach a stage $H_j\le\gamma/2$, in view
of \eqref{smooth:potential-upper}. It stops earlier, and hence
$\sigma\ge e^{\gamma/4}=(1+\delta_0)^{1/4}$.

At the stopping stage $h=h_0*\pi$, so
\[
 \beta\|h_0*\mu_D\|_\infty
 \ge \beta\|(h_0*\mu_D)*\pi\|_\infty
 =\beta\|h*\mu_D\|_\infty>\sigma.
\]
This proves \eqref{smooth:gain}; it uses only the last Bohr set
constructed. Finally, $H_j>\gamma/2$ gives
$\max(1,H_j)\ll H_j=2\log\sigma$, so
\eqref{smooth:step-rank} proves \eqref{smooth:rank}.
The radius bound is \eqref{smooth:step-radius}.
\end{proof}

\section{From a progression deficit to an energy surplus}
\label{red:section}

We give the lifting and sifting arguments needed below. Related
formulations appear in \cite{BloomSisaskKM,Raghavan}. We use a single smaller Bohr
set in the moment estimate. Balancing against a slightly enlarged
Bohr set makes the mixed terms exact on the required support.

For a nonempty set $V$ write $\nu_V=\mu_V\circ\mu_V$. Thus $\nu_V$
is a probability density and
$\widehat{\nu_V}=|\widehat{\mu_V}|^2\ge0$.

\begin{lemma}[A common translate]\label{red:common-translate}
Let $A\subseteq B$ have relative density $\alpha>0$, and let
$0<\epsilon<1/4$. Suppose $B$ is a Bohr set, $t>0$, and
\[
                         |B|\ge(1-\epsilon)|B_{1+t}|.
\]
Let $V_1,V_2$ be nonempty symmetric subsets of $B_t$. Then either
there are $i\in\{1,2\}$ and $x\in G$ such that
\[
             \frac{|(A-x)\cap V_i|}{|V_i|}\ge(1+2\epsilon)\alpha,
\]
or there is an $x\in G$ for which
\[
             \frac{|(A-x)\cap V_i|}{|V_i|}\ge(1-4\epsilon)\alpha
                         \qquad(i=1,2).
\]
\end{lemma}

\begin{proof}
Put $\beta=\m(B)$ and $F_i=\beta\mu_A*\mu_{V_i}$. Each $F_i$
is supported on $B_{1+t}$ and satisfies
\[
             \E_{x\in B_{1+t}}F_i(x)
                    =\frac{|B|}{|B_{1+t}|}\ge1-\epsilon.
\]
Suppose the first alternative fails. Then $F_i<1+2\epsilon$
everywhere. If $P_i=\{x\in B_{1+t}:F_i(x)<1-4\epsilon\}$,
the preceding average implies $|P_i|<|B_{1+t}|/2$. Indeed, an
average of a function bounded strictly above by $1+2\epsilon$
cannot be at least $1-\epsilon$ if at least half its values are
less than $1-4\epsilon$. Hence some $x$ lies outside $P_1\cup P_2$.
Since $V_i$ is symmetric,
\[
                  F_i(x)=\frac{|(A-x)\cap V_i|}{\alpha|V_i|},
\]
which proves the second alternative.
\end{proof}

\begin{lemma}[Lifting and unbalancing]\label{red:moment}
There is an absolute constant $c_0>0$ with the following property.
Let $B$ and $U$ be regular Bohr sets of rank at most $d\ge1$, with
$U\subseteq B_{c_0/d}$. Let $A\subseteq B$ be nonempty, and let
$C\subseteq U$ have relative density $\gamma>0$. Write
$\beta=\m(B)$ and $f=\mu_A$.
Choose a regular shrink $E=U_s$, where
\[
                         \frac{c_0}{2d}\le s\le\frac{c_0}{d}.
\]
Then at least one of the following holds:
\begin{enumerate}
\item
$\ip{f*f}{\mu_C}\ge(2\beta)^{-1}$;
\item
there is an integer $p\ll\log(2/\gamma)$ such that
\[
                   \|\beta(f\circ f)\|_{L^p(\nu_E)}
                                      \ge1+\frac1{100}.
\]
\end{enumerate}
The set $E$ has the same frequency list as $U$.
\end{lemma}

\begin{proof}
Choose $c_0$ sufficiently small. Put
\[
 B^+=B_{1+c_0/d},\qquad \beta_+=\m(B^+),\qquad
 u=\mu_{B^+},\qquad g=f-u,\qquad \lambda=\beta/\beta_+.
\]
Regularity of $B$ gives $\beta_+/\beta=1+O(c_0)$; in particular,
we may arrange $1-\lambda\le1/1000$.

For every $x\in U$ we have the exact identity
\begin{equation}\label{red:mixed-exact}
                              f*u(x)=\beta_+^{-1}.
\end{equation}
Indeed, if $a\in A\subseteq B$, then $x-a\in B^+$.
The same identity holds with $-x$ in place of $x$. Moreover,
$B\subseteq B^+\cap(x+B^+)$, so symmetry of $B^+$ gives
\begin{equation}\label{red:background}
              \frac{\beta}{\beta_+^2}\le u*u(x)\le\frac1{\beta_+}
                                      \qquad(x\in U).
\end{equation}

Suppose the first alternative fails. Expanding $g*g$, using
\eqref{red:mixed-exact} and the upper bound in \eqref{red:background},
we obtain
\[
 \ip{g*g}{\mu_C}
 \le \frac1{2\beta}-\frac1{\beta_+}
 \le-\frac3{8\beta}.
\]
Choose an even integer $q\ge2$ with
\[
              q\ll\log(2/\gamma),\qquad \gamma^{-1/q}\le3/2.
\]
H\"older's inequality on $U$ gives
\begin{equation}\label{red:holder}
                         \|g*g\|_{L^q(\mu_U)}\ge\frac1{4\beta}.
\end{equation}

We next change the averaging measure to $\nu_E$. Its support is
contained in $U_{2c_0/d}$, and regularity of $U$ gives the pointwise
majorization
\begin{equation}\label{red:majorize}
                   \mu_U\le2\mu_{U_{1+2c_0/d}}*\nu_E.
\end{equation}
For $x\in U$, the convolution on the right before multiplication by
$2$ equals $\m(U_{1+2c_0/d})^{-1}$, while
$\m(U_{1+2c_0/d})\le2\m(U)$; outside $U$ the assertion is immediate.

For each $t\in G$, the Fourier triangle inequality and
$\widehat{\nu_E}\ge0$ give
\begin{equation}\label{red:fourier-lift}
 \E_x(g*g)(x)^q\nu_E(x-t)
             \le\E_x(g\circ g)(x)^q\nu_E(x).
\end{equation}
To verify this, the Fourier transform of $(g*g)^q$ is the $q$-fold
convolution, on the dual group, of $\widehat g^{\,2}$. Its absolute
value is bounded by the corresponding convolution of
$|\widehat g|^2$, which is the Fourier transform of $(g\circ g)^q$.
The translation of $\nu_E$ contributes only unit complex factors.
Combining \eqref{red:majorize} and \eqref{red:fourier-lift}, and
recalling that $q$ is even, yields
\[
 \|g*g\|_{L^q(\mu_U)}^q
                       \le2\|g\circ g\|_{L^q(\nu_E)}^q.
\]
Thus, by \eqref{red:holder},
\begin{equation}\label{red:balanced-moment}
                        \|\beta(g\circ g)\|_{L^q(\nu_E)}\ge1/8.
\end{equation}

For completeness, a binomial argument supplies the required
unbalancing. Put $F=\beta(g\circ g)$. For every integer $k\ge0$,
\[
                            \E_x F(x)^k\nu_E(x)\ge0,
\]
since $\widehat F\ge0$ and $\widehat{\nu_E}\ge0$. Therefore
\[
 \|1+F\|_{L^{16q}(\nu_E)}^{16q}
 \ge\binom{16q}{q}\|F\|_{L^q(\nu_E)}^q
 \ge16^q8^{-q}=2^q.
\]
Here $\binom{16q}{q}\ge16^q$, by the product formula for binomial
coefficients. Consequently
\begin{equation}\label{red:unbalanced}
                         \|1+F\|_{L^{16q}(\nu_E)}\ge2^{1/16}.
\end{equation}

It remains to return to $f$. The support of $\nu_E$ is contained
in $U$. Since $u$ is symmetric, the two mixed terms in $g\circ g$
are $f*u(x)$ and $f*u(-x)$ there. Equations
\eqref{red:mixed-exact} and \eqref{red:background} give
\[
 0\le 1+\beta(g\circ g)(x)-\beta(f\circ f)(x)
       =1-2\lambda+\beta u*u(x)\le1-\lambda\le1/1000.
\]
The lower bound follows from $\beta u*u(x)\ge\lambda^2$.
By the triangle inequality and \eqref{red:unbalanced},
\[
 \|\beta(f\circ f)\|_{L^{16q}(\nu_E)}
          \ge2^{1/16}-1/1000\ge1+1/100.
\]
Taking $p=16q$ proves the lemma.
\end{proof}

\begin{lemma}[A symmetric sifting step]\label{red:sifting}
Let $A\subseteq B$ have relative density $\alpha>0$, where
$\beta=\m(B)>0$, and let $E$ be any nonempty set. Suppose
$p\ge10^4$ is an integer and
\[
                 \|\beta(\mu_A\circ\mu_A)\|_{L^p(\nu_E)}
                                    \ge1+\frac1{100}.
\]
There is a nonempty $Y\subseteq E$ such that
\[
             \frac{|Y|}{|E|}\ge\frac{\alpha^p}{4},\qquad
             \beta\|\mu_A*\mu_Y\|_2^2\ge1+\frac1{200}.
\]
\end{lemma}

\begin{proof}
Put $a_0=\m(A)=\alpha\beta$, $H=\mu_A\circ\mu_A$, and
$M=\|H\|_{L^p(\nu_E)}$. For a uniformly distributed tuple
$s=(s_1,\ldots,s_p)\in G^p$, define
\[
            Y_s=E\cap(A+s_1)\cap\cdots\cap(A+s_p),\qquad
            \delta_s=|Y_s|/|E|.
\]
Independence of the shifts gives
\begin{equation}\label{red:sift-identities}
                 \E_s\delta_s=a_0^p,\qquad
                 Z:=\E_s\delta_s^2=a_0^{2p}M^p.
\end{equation}
More generally, for every function $w:G\to\mathbb R$,
\begin{equation}\label{red:weighted-sift}
 \E_s\delta_s^2\E_{x,y\in Y_s}w(x-y)
       =a_0^{2p}\E_{x,y\in E}H(x-y)^p w(x-y),
\end{equation}
where the summand is defined to be zero if $Y_s$ is empty. To see
this, fix $x,y\in E$ and note that the probability they belong to
all $A+s_i$ equals $(a_0^2H(x-y))^p$.

Give the tuples the probability distribution with density
$\delta_s^2/Z$ relative to the uniform distribution on $G^p$,
and denote expectation for this distribution by $\E_*$. On its
support $\delta_s>0$. By
\eqref{red:sift-identities},
\[
           \E_*\delta_s^{-1}=(a_0M)^{-p}\le\alpha^{-p}.
\]
Put $\epsilon=1/1000$ and
$S=\{x:H(x)\le(1-\epsilon)M\}$. Equation
\eqref{red:weighted-sift} gives
\[
         \E_*\E_{x,y\in Y_s}1_S(x-y)\le(1-\epsilon)^p.
\]
Markov's inequality shows that with positive probability both
\[
 \delta_s\ge\alpha^p/4,
 \qquad
 \E_{x,y\in Y_s}1_S(x-y)\le4(1-\epsilon)^p
\]
hold. Choose such a tuple and put $Y=Y_s$. Since
$4(1-\epsilon)^p\le\epsilon$ for $p\ge10^4$,
\[
 \begin{split}
 \beta\|\mu_A*\mu_Y\|_2^2
 &=\beta\E_{x,y\in Y}H(x-y)\\
 &\ge(1-\epsilon)^2\beta M
 \ge(1-1/1000)^2(1+1/100)
 \ge1+1/200.
 \end{split}
\]
This proves the assertion.
\end{proof}

\section{The density increment and its iteration}
\label{red:iteration-section}

We now work in an abelian group $G$ of odd order, so that multiplication
by $2$ is an automorphism. For a set $A\subseteq G$, let
\[
 T(A)=|\{(x,y,z)\in A^3:x+z=2y\}|.
\]
The count includes the constant progressions. Translating $A$ leaves
$T(A)$ unchanged, and restricting $A$ can only decrease it.

\begin{proposition}[Density increment]\label{red:increment}
There are absolute constants $C,L_0>0$ with the following property.
Let $0<\alpha_0\le1$ and put
\[
                         L=\max\{L_0,\log(2/\alpha_0)\}.
\]
Suppose $B_0$ is a regular Bohr set of rank $1\le d\le L^5$ and
radius $0<r\le1$, and $A\subseteq B_0$ has relative density
$\alpha\ge\alpha_0$. Then either
\begin{equation}\label{red:many-progressions}
             T(A)\ge\tfrac14\alpha^3|G|^2(rL^{-140})^{2d},
\end{equation}
or there are a regular Bohr set $D\subseteq B_0$, a translate $x$,
and $\sigma\ge1+2^{-12}$ such that
\begin{align}
 \frac{|(A-x)\cap D|}{|D|}&\ge\sigma\alpha,
 \label{red:density-gain}\\
 \operatorname{rk}D&\le d+C L^2\log(2L)\log\sigma,
 \label{red:rank-gain}\\
 \operatorname{rad}D&\ge rL^{-140}.
 \label{red:radius-gain}
\end{align}
The Bohr sets in the conclusion may be represented with radii at
most one.
\end{proposition}

\begin{proof}
All constants in this proof are absolute. Set
\[
              \tau=L^{-12},\qquad
              \epsilon_0=2^{-13},\qquad \theta=1-4\epsilon_0=1-2^{-11}.
\]
By Lemma~\ref{prelim:regularity}, choose regular shrinks
\[
 B=(B_0)_{s_1},\quad \tau/2\le s_1\le\tau,
 \qquad
 B'=B_{s_2},\quad \tau/20\le s_2\le\tau/10.
\]
Both have rank at most $d$. Since $d\le L^5$, regularity of $B_0$
and a sufficiently large choice of $L_0$ give
\[
                         |B_0|\ge(1-\epsilon_0)|(B_0)_{1+\tau}|.
\]
Apply Lemma~\ref{red:common-translate} with $V_1=B$ and $V_2=B'$.
Its first alternative is already the required density increment:
take $D=B$ or $B'$, and $\sigma=1+2^{-12}$. These sets have rank
at most $d$ and radius at least $rL^{-24}/40\ge rL^{-140}$.

Otherwise a common translate $A-x_0$ has intersections
\[
 A_1=(A-x_0)\cap B,\qquad A_2=(A-x_0)\cap B'
\]
of relative densities $\alpha_1,\alpha_2\ge\theta\alpha$ in $B,B'$.
Put $\beta=\m(B)$, $f=\mu_{A_1}$, $U=2\cdot B'$, and
$C=2\cdot A_2$. Multiplication by $2$ is an automorphism, so $U$
is a regular Bohr set of rank at most $d$ and the same radius as
$B'$. The relative density of $C$ in $U$ is $\alpha_2$. The triangle
inequality for characters gives
\[
                         U\subseteq B_{2s_2}\subseteq B_{\tau/5}
                                      \subseteq B_{c_0/d},
\]
where the last inclusion holds once $L_0$ is sufficiently large.

Choose the regular shrink $E=U_s$ from Lemma~\ref{red:moment}.
If its first alternative holds, the number of triples with endpoints
in $A_1$ and midpoint in $A_2$ is
\[
 \frac{|A_1|^2|A_2|}{|G|}\ip{f*f}{\mu_C}
 \ge\frac12\alpha_1^2\alpha_2|B||B'|
 \ge\frac14\alpha^3|B||B'|.
\]
All these triples lie in $A-x_0$. The Bohr size bound
(Lemma~\ref{prelim:bohr-size}) and the radius bounds for $B,B'$
give \eqref{red:many-progressions}.

In the remaining case,
\[
                        \|\beta(f\circ f)\|_{L^p(\nu_E)}\ge1+1/100
\]
for an integer $p\ll\log(2/\alpha_2)\ll L$. Increase $p$ if
necessary so that $p\ge10^4$, which preserves this estimate by
monotonicity of norms on the probability space $(G,\nu_E)$.
It remains true that $p\ll L$. Lemma~\ref{red:sifting} supplies
$Y\subseteq E$ with
\begin{equation}\label{red:energy-seed}
 \beta\|f*\mu_Y\|_2^2\ge1+1/200,
 \qquad
 \log\frac{|E|}{|Y|}\le p\log(1/\alpha_1)+\log4\ll L^2.
\end{equation}

We check the remaining hypotheses of the local smoothing theorem.
Since $s\le c_0/d$ and $c_0$ is small,
\[
                         E_2\subseteq U\subseteq B_{\tau/5}
                                           \subseteq B_{\tau/2}.
\]
Also $f$ is supported on $B$ and
\[
                         \beta\|f\|_\infty=\alpha_1^{-1}\le e^{2L}.
\]
Writing $r_E$ for the radius of $E$, the choices of the three shrinks
give
\begin{equation}\label{red:seed-radius}
 r_E\ge\frac{c_0}{2d}\frac{\tau}{20}\frac{\tau}{2}r
       \ge\frac{c_0}{80}rL^{-29}\ge rL^{-40}.
\end{equation}
The last inequality follows by increasing $L_0$.

Apply Proposition~\ref{smooth:local} with the fixed surplus
$\delta_0=1/200$ and the absolute constant in
\eqref{red:energy-seed}. We obtain a regular $D\subseteq E_{L^{-40}}$
and a gain $s_0\ge(1+1/200)^{1/4}$ such that
\[
 \beta\|f*\mu_D\|_\infty\ge s_0,
 \qquad
 \operatorname{rk}D\le d+C L^2\log(2L)\log s_0,
 \qquad
 \operatorname{rad}D\ge r_E L^{-70}\ge rL^{-110}.
\]
In particular $D\subseteq B_0$. Some translate of $D$ has density
at least $s_0\alpha_1\ge\theta s_0\alpha$ in $A_1$, and hence in
$A-x_0$. Set $\sigma=\theta s_0$. The numerical constants satisfy
\[
 \theta(1+1/200)^{1/4}>1+2^{-12},\qquad
 \theta^2(1+1/200)^{1/4}>1.
\]
It follows that $\sigma\ge1+2^{-12}$ and
$\log s_0\le2\log\sigma$. This gives
\eqref{red:density-gain}--\eqref{red:radius-gain}, after changing
the absolute constant $C$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:count}]
Let $A_0=A\subseteq G=\mathbb Z/P\mathbb Z$ have density
$\alpha_0>0$, and put
\[
 \lambda=\log(2/\alpha_0),\qquad L=\max\{L_0,\lambda\}.
\]
Represent $G$ as the regular Bohr set with the trivial character
and radius one, so its rank is one. Apply
Proposition~\ref{red:increment} repeatedly. Whenever an increment
is obtained, replace $A_i\subseteq B_i$ by
\[
                     A_{i+1}=(A_i-x_i)\cap B_{i+1},
\]
where $B_{i+1}$ is the Bohr set supplied by the proposition. Let
$\alpha_i=|A_i|/|B_i|$, and let $d_i,r_i$ be the rank and radius
of $B_i$.

If the successive guaranteed gains are $\sigma_0,\ldots,\sigma_{j-1}$,
then
\[
 \sum_{i<j}\log\sigma_i
       \le\log(\alpha_j/\alpha_0)\le\log(1/\alpha_0)\le L.
\]
Since every $\sigma_i\ge1+2^{-12}$, there are at most $O(L)$
increments. At every stage,
\begin{equation}\label{red:iteration-cost}
 d_j\le1+C L^3\log(2L),\qquad
 \log(1/r_j)\le140j\log L\ll L\log(2L).
\end{equation}
Increase the absolute constant $L_0$, if necessary, so that the
first bound is at most $L^5$. Thus every application of the
increment proposition meets its rank hypothesis. The process must
terminate with its first alternative, since otherwise the density
would exceed one.

Translation invariance and monotonicity under restriction give
$T(A_0)\ge T(A_j)$ at the terminal stage. By
\eqref{red:many-progressions} and \eqref{red:iteration-cost},
\[
 \begin{split}
 T(A_0)
 &\ge\tfrac14\alpha_j^3P^2(r_jL^{-140})^{2d_j}\\
 &\ge P^2\exp\bigl(-C L^4(\log(2L))^2\bigr).
 \end{split}
\]
Here $\log(1/\alpha_j)\le L$. Since $L_0$ is absolute and
$\lambda\ge\log2$, replacing $L$ by $\lambda$ changes only the
absolute constant. This proves Theorem~\ref{main:count}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:roth}]
It suffices to consider sufficiently large $N$. Let
$A\subseteq\{1,\ldots,N\}$ contain no nonconstant three-term
arithmetic progression. We may assume that $A$ is nonempty. By
Bertrand's postulate, choose an odd
prime $P$ with $2N<P<4N$, and regard $A$ as a subset of
$\mathbb Z/P\mathbb Z$. If $x,y,z\in\{1,\ldots,N\}$, then
$|x+z-2y|<2N<P$, so a congruence $x+z=2y\pmod P$ is an equality
over the integers. Consequently $T(A)=|A|$.

Put $\alpha=|A|/P$ and $\lambda=\log(2/\alpha)$. Theorem~\ref{main:count}
gives
\[
 P^2\exp\bigl(-C\lambda^4(\log(2\lambda))^2\bigr)
                \le |A|\le P,
\]
and hence
\begin{equation}\label{red:invert}
                        \log P\le C\lambda^4(\log(2\lambda))^2.
\end{equation}
If $\lambda\ge\log P$, the desired conclusion is immediate.
Otherwise $\log(2\lambda)\le\log(2\log P)$, so
\eqref{red:invert} implies
\[
 \lambda\gg
 \left(\frac{\log P}{(\log\log(3P))^2}\right)^{1/4}
 \gg
 \left(\frac{\log N}{(\log\log(3N))^2}\right)^{1/4}.
\]
Finally $|A|=2Pe^{-\lambda}\le8Ne^{-\lambda}$. Changing the
absolute constants to include bounded $N$ proves
Theorem~\ref{main:roth}.
\end{proof}


\begin{thebibliography}{10}

\bibitem{Behrend}
F.~A. Behrend,
\emph{On sets of integers which contain no three terms in arithmetical
progression},
Proc. Nat. Acad. Sci. U.S.A. \textbf{32} (1946), 331--332.
\href{https://doi.org/10.1073/pnas.32.12.331}{doi:10.1073/pnas.32.12.331}.

\bibitem{BS-improvement}
T.~F. Bloom and O. Sisask,
\emph{An improvement to the Kelley--Meka bounds on three-term arithmetic
progressions},
preprint, 2023.
\href{https://arxiv.org/abs/2309.02353}{arXiv:2309.02353}.

\bibitem{BloomSisaskKM}
T.~F. Bloom and O. Sisask,
\emph{The Kelley--Meka bounds for sets free of three-term arithmetic
progressions},
Essential Number Theory \textbf{2} (2023), 15--44.
\href{https://arxiv.org/abs/2302.07211}{arXiv:2302.07211}.

\bibitem{CS}
E. Croot and O. Sisask,
\emph{A probabilistic technique for finding almost-periods of convolutions},
Geom. Funct. Anal. \textbf{20} (2010), 1367--1396.
\href{https://arxiv.org/abs/1003.2978}{arXiv:1003.2978}.

\bibitem{KLM}
Z. Kelley, S. Lovett and R. Meka,
\emph{Explicit separations between randomized and deterministic
Number-on-Forehead communication},
Electronic Colloquium on Computational Complexity, Report TR23-124,
2023 (revised 2024).
\url{https://eccc.weizmann.ac.il/report/2023/124/}.

\bibitem{KM}
Z. Kelley and R. Meka,
\emph{Strong bounds for 3-progressions},
preprint, 2023.
\href{https://arxiv.org/abs/2302.05537}{arXiv:2302.05537}.

\bibitem{Raghavan}
R. Raghavan,
\emph{Improved bounds for 3-progressions},
preprint, 2026.
\href{https://arxiv.org/abs/2603.27045v3}{arXiv:2603.27045v3}.

\bibitem{Roth}
K.~F. Roth,
\emph{On certain sets of integers},
J. London Math. Soc. \textbf{28} (1953), 104--109.
\href{https://doi.org/10.1112/jlms/s1-28.1.104}{doi:10.1112/jlms/s1-28.1.104}.

\bibitem{Sanders}
T. Sanders,
\emph{Additive structures in sumsets},
Math. Proc. Cambridge Philos. Soc. \textbf{144} (2008), 289--316.
\href{https://arxiv.org/abs/math/0605520}{arXiv:math/0605520}.

\bibitem{SS}
T. Schoen and O. Sisask,
\emph{Roth's theorem for four variables and additive structures in sums
of sparse sets},
Forum Math. Sigma \textbf{4} (2016), e5, 28 pp.
\href{https://arxiv.org/abs/1408.2568}{arXiv:1408.2568}.

\end{thebibliography}
\end{document}